\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=0.98in,top=0.9in,bottom=0.91in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,tabularx,array,enumitem}
\usepackage{tikz,xcolor,graphicx,caption,fancyhdr,needspace,placeins}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163746}
\definecolor{accent}{HTML}{166E6E}
\definecolor{rust}{HTML}{A54E36}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdftitle={A Borel Tait colouring without a measurable four-colouring},pdfsubject={Proposed proofs in measurable combinatorics},pdfauthor={Proofs and People project draft}}
\newtheorem{theorem}{Theorem}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\begin{document}
\thispagestyle{plain}
{\color{accent}\sffamily\small\bfseries PROOFS \& PEOPLE\enspace /\enspace PROPOSED PROOF}\par
\vspace{.6em}
{\color{ink}\raggedright\fontsize{24}{27}\selectfont\bfseries A Borel Tait colouring without a measurable four-colouring\par}
\vspace{.4em}
{\small 23 November 2026}\par
\vspace{.55em}\hrule\vspace{.65em}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000039}{\underline{Proofs and People project P000039}} to join the team or volunteer to coordinate it.\par}\medskip

We construct a one-ended hyperfinite probability-measure-preserving plane triangulation with measurable chromatic number five. Every component is 3-connected, has treewidth three, and has exactly 24 proper four-colourings with named colours. Its cubic dual nevertheless has an explicit Borel three-edge-colouring. The obstruction survives independent random vertex labels. A simpler two-ended example explains why the fifth colour is needed before the one-ended construction is introduced. This gives an affirmative answer to the first question in \cite[Question~6.6]{hst}.\par

\section{The triangulation and its colouring problem}\label{sec:tait}
\begingroup

\newcommand{\F}{\mathbb F}

\newcommand{\N}{\mathbb N}

\newcommand{\K}{\mathbb K}

Identify a four-colour palette with the Klein group $\K=\F_2^2$. In a properly four-coloured plane triangulation, assign each edge the difference of its endpoint colours. The three edges of each triangle then receive the three distinct nonzero elements of $\K$, giving a proper three-edge-colouring of the cubic dual, also called a Tait colouring. Conversely, on a triangulation of the plane, a Tait colouring gives a four-colouring by integrating its edge values from a base vertex. The sum around each triangle is zero, so the integral is independent of the path. For the classical finite formulation see \cite{mohar}. We examine what happens when one must colour a measurable family of components simultaneously.

A \emph{graphing} here means a bounded-degree Borel graph on a standard probability space whose connectedness relation preserves the probability measure. Its measurable chromatic number $\chi_\mu$ is the least number of colours needed for a measurable proper colouring on a conull invariant set. We write $\chi_B$ for its Borel chromatic number on the entire domain. A graphing is \emph{hyperfinite} if its connectedness relation is the increasing union of finite Borel equivalence relations, modulo null sets.

\begin{theorem}\label{tait:thm:main}
There is a hyperfinite graphing $G$ with a Borel oriented plane triangulation on each component and the following properties.
\begin{enumerate}[nosep]
\item Every component is one-ended, 3-connected and uniquely four-colourable up to permutation. Its treewidth is three and its maximum degree is at most ten.
\item Its cubic dual has a Borel proper three-edge-colouring.
\item $\chi_\mu(G)=\chi_B(G)=5$. The lower bound on $\chi_\mu$ persists on the extension obtained by independently labelling the vertices with uniform random numbers in $[0,1]$.
\end{enumerate}
\end{theorem}

Hsu, Sium and Thornton prove that every locally finite planar hyperfinite pmp graph is measurably five-colourable and ask whether four colours can fail \cite[Theorem~1.2 and Question~6.6]{hst}. Theorem~\ref{tait:thm:main} gives sharpness within one-ended triangulations for which the dual colouring is already supplied. Their question about percolation quotients of the square grid concerns a different family. Earlier work of Tim\'ar gives equivariant five-colourings for stationary Euclidean random maps under geometric hypotheses \cite{timar}.

\paragraph{A two-ended warm-up.}
Sharpness of the numerical bound alone has a short proof. On the circle with Lebesgue measure take the rotation $T(x)=x+\alpha\bmod 1$, where $\alpha=\sqrt{5}/10$. Join $x$ to $T^i x$ for $i=\pm1,\pm2,\pm3$. Every component is the third power of a bi-infinite path. Its finite intervals are stacked sphere triangulations with exposed end faces. To construct the embedding, start with a tetrahedron and successively stack the next vertex on the last triple. The positive side faces, in integer orbit coordinates, are $(i,i+1,i+3)$ and $(i+2,i,i+3)$. These translation-invariant rules give a Borel planar rotation system, since they agree on every finite interval with its stacked embedding. The graphing is hyperfinite, as its connectedness relation comes from a $\mathbb Z$-action.

Four consecutive vertices form a clique, forcing $C(T^4x)=C(x)$ in any four-colouring. Ergodicity of $T^4$ would make a measurable $C$ essentially constant. Conversely, the five equal half-open arcs of the circle are independent sets because each of $\alpha,2\alpha,3\alpha$ has distance greater than $1/5$ from the nearest integer. Thus this graph has measurable and Borel chromatic number five. The construction below replaces its two ends by one and gives the dual a Borel Tait colouring.

\section{A finite triangulation with three marked faces}

Let $F$ have vertex set $\{1,\ldots,18\}$, with two distinct vertices adjacent when their labels differ by at most three. Embed the complete graph on $\{1,2,3,4\}$ as the boundary of the oriented tetrahedron $[1,2,3,4]$. For $j=5,\ldots,18$, insert $j$ into face $(j-3,j-2,j-1)$ and join it to its three corners. This gives $F$ as a sphere triangulation. The reference colouring is
\[
 c(i)=1+((i-1)\bmod 4).
\]
Every four-colouring of $F$ is $\sigma\circ c$ for a unique $\sigma\in S_4$. Indeed, four consecutive vertices form a clique and each new vertex must repeat the colour of the vertex four places earlier.

Use three pairwise vertex-disjoint faces $P,L,R$ as indicated below. The positively oriented orders are read using the initial orientation of the tetrahedron and the induced orientations after subdivision.
\[
\begin{array}{c|c|c}
\text{face}&\text{positive boundary order}&\text{reference colours in that order}\\ \hline
P&(1,3,2)&(1,3,2)\\
L&(6,7,9)&(2,3,1)\\
R&(16,14,17)&(4,2,1)
\end{array}
\]
For example, subdividing a positively oriented triangle $(a,b,c)$ with a vertex $d$ produces positively oriented triangles $(a,b,d),(b,c,d),(c,a,d)$. This verifies the displayed orders directly. Set $\kappa=(1\,2)(3\,4)$. We will identify $P$ with either $L$ or $R$. For $L$, match equal reference colours. For $R$, match colour $a$ in $P$ to colour $\kappa(a)$ in $R$. Both identifications reverse the positive boundary order and hence paste the two oriented pieces consistently.

\begin{figure}[htbp]
\centering
\definecolor{portgreen}{HTML}{147B72}
\definecolor{portred}{HTML}{B64E33}
\begin{tikzpicture}[x=0.91cm,y=0.91cm, font=\small]
\foreach \j in {1,...,18}{
  \pgfmathtruncatemacro{\pos}{mod(\j-1,3)}
  \pgfmathtruncatemacro{\layer}{floor((\j-1)/3)}
  \pgfmathsetmacro{\rad}{3.15-0.51*\layer}
  \coordinate (v\j) at ({90+120*\pos}:\rad);
}
\fill[portgreen!28] (v6)--(v7)--(v9)--cycle;
\fill[portred!32] (v14)--(v16)--(v17)--cycle;
\foreach \j in {2,...,18}{
  \pgfmathtruncatemacro{\start}{max(1,\j-3)}
  \pgfmathtruncatemacro{\stop}{\j-1}
  \foreach \i in {\start,...,\stop} \draw[black!46,line width=0.42pt] (v\i)--(v\j);
}
\draw[black!85,line width=0.9pt] (v1)--(v2)--(v3)--cycle;
\draw[portgreen,line width=1.2pt] (v6)--(v7)--(v9)--cycle;
\draw[portred,line width=1.2pt] (v14)--(v16)--(v17)--cycle;
\foreach \j in {1,...,18}{
  \node[fill=white,inner sep=0.55pt, font=\scriptsize] at (v\j) {\j};
}
\begin{scope}[shift={(3.18,0.52)}]
\node[align=left,anchor=west,font=\small\bfseries] at (0,1.5) {Gluing a child to its parent};
\node[align=left,anchor=west] at (0,0.89) {$P$ is the outer face $(1,2,3)$.};
\draw[portgreen,line width=2pt] (0,0.22)--(0.38,0.22);
\node[anchor=west] at (0.48,0.22) {Bit $0$ attaches $P$ to $L$.};
\node[anchor=west,font=\footnotesize] at (0.48,-0.23) {Match equal reference colours.};
\draw[portred,line width=2pt] (0,-0.96)--(0.38,-0.96);
\node[anchor=west] at (0.48,-0.96) {Bit $1$ attaches $P$ to $R$.};
\node[anchor=west,font=\footnotesize] at (0.48,-1.41) {Apply $(1\,2)(3\,4)$ to the colours.};
\end{scope}
\end{tikzpicture}
\caption{The finite piece. Numbers identify vertices. The reference colours repeat in the order $1,2,3,4$. The green and red triangular faces are $L$ and $R$, respectively.}
\label{fig:piece}
\end{figure}

\section{The graphing}

Let $\Omega=\{0,1\}^{\N}$ have its fair product law $\lambda$, and take
\[
 X=\{0,1,2,\ldots\}\times\Omega,\qquad
 \mu_X(\{n\}\times A)=2^{-n-1}\lambda(A).
\]
For $b\in\{0,1\}$ join $(n,bx)$ to its parent $(n+1,x)$. Here $bx$ denotes prefixing the digit $b$ to $x$. These are measure-preserving partial bijections since $2^{-n-1}/2=2^{-(n+1)-1}$. Each component is a tree with a single end. Indeed, each vertex has finitely many descendants, and any two vertices in a component have a common ancestor. Keeping just the edges between levels at most $m$ gives finite components. Above level $m$ take singletons. These relations increase to the whole connectedness relation.

Put a copy $F_t$ of $F$ at each tree vertex $t$. Glue $P$ of the child $t=(n,bx)$ to face $L$ of its parent if $b=0$, and to face $R$ if $b=1$, with the identifications above. The interior of each glued triangular face is removed from both pieces and its three boundary edges are retained once. The unglued faces at the leaves are kept. Call the resulting graph $G$.

Every glued vertex belongs to two pieces and has a unique representative outside the $P$ face of its own piece. The vertex space can therefore be taken to be $X\times\{4,\ldots,18\}$ with the product of $\mu_X$ and uniform measure on the fifteen labels. The edges form a Borel set, since each edge is read in a finite piece and replacing a $P$-vertex by its representative uses one parent step. Two representatives are connected exactly when their base vertices are connected. To verify that this finite amplification is pmp, partition any partial bijection along the relation by the source and target fibre positions and apply invariance on $X$. The same amplification of the finite subrelations proves hyperfiniteness. A null set has null saturation, so all proper-colouring identities below may be imposed simultaneously on entire components of full measure.

Take a vertex of the base tree and exhaust its component by the descendant subtrees of its successive ancestors. The pieces over a complete finite descendant subtree, with the interior of the top $P$ face removed, form a closed triangulated disk. Indeed, filling each child face with another such disk preserves this property. Every disk in the exhaustion lies in the interior of the next one since $P,L,R$ are disjoint. Their union is a triangulation of the plane, as one sees by identifying the first disk with a round disk and extending the identification over each successive annulus. The finite face orientations paste consistently and give Borel cyclic orders at vertices. In particular this is a Borel planar graph in the rotation-system sense of \cite{hst}.

The graph has one end. Outside a sufficiently large descendant disk containing a given finite vertex set in its interior, all remaining pieces are connected through the one infinite branch of the base tree and its attached finite subtrees. Any vertices left inside that disk form a finite set. A vertex loses two duplicated seam neighbours upon gluing, so its degree is at most $6+6-2=10$, and an unglued vertex has degree at most six. Each piece remains connected on deletion of any two vertices, and each glued triangle retains a vertex. This proves 3-connectivity. The four-vertex bags $\{i,i+1,i+2,i+3\}$ in their path order give a width-three tree decomposition of each piece. Join the decompositions of neighbouring pieces by a link between bags containing the seam triangle. The resulting tree gives a width-three decomposition of the full component, and the presence of a $K_4$ gives the matching lower bound.

Finally, deciding a four-colouring on any one piece forces a unique colouring on each adjacent piece through its three seam vertices. The incidence graph of the pieces is a tree, so this propagation both exists and is unique. Every component has exactly $4!$ named four-colourings.

\section{Edge differences and the obstruction}

Give colours $1,2,3,4$ the values $(0,0),(0,1),(1,0),(1,1)$ in $\K$, respectively. Then $\kappa$ is translation by $(0,1)$. On every piece assign edge $\{i,j\}$ the difference $c(i)-c(j)$ in $\K$. Translation leaves differences invariant, so the two prescriptions on each seam edge coincide. This is a Borel edge labelling whose values on each remaining triangular face are the three distinct nonzero elements of $\K$. Transferring the label on an edge to its dual edge gives the asserted Borel Tait colouring. The faces may be encoded as a base-tree vertex together with an unglued face of its finite piece, so the dual and the transfer map are Borel.

Suppose a measurable proper four-colouring exists. On the piece at $(n,x)$ it has the form $\sigma_n(x)\circ c$. The permutation $\sigma_n(x)$ is measurable by reading a single four-clique. Agreement on a glued triangle determines it on three colours, hence on the entire palette, giving
\[
 \sigma_n(bx)=\sigma_{n+1}(x)\circ \kappa^b .
\]
Define $f_n(x)=1$ if $\sigma_n(x)(1)<\sigma_n(x)(2)$ and $f_n(x)=-1$ otherwise. Then
\[
 f_n(bx)=(-1)^b f_{n+1}(x),\qquad
 f_0(x)=(-1)^{x_1+\cdots+x_m} f_m(x_{m+1},x_{m+2},\ldots).
\]
If $h$ depends only on $x_1,\ldots,x_r$, integrating the second identity with $m=r+1$ gives $\int h f_0\,d\lambda=0$ by averaging over $x_{r+1}$. Such cylinder functions span a dense subspace of $L^2(\lambda)$, whereas $\|f_0\|_2=1$. This proves $\chi_\mu(G)\ge5$.

For the upper bound, give every piece the same word of colours in vertex order, namely
\[
 (1,2,3,4,\;1,2,3,4,\;1,2,5,3,\;4,1,5,3,\;2,1).
\]
Every consecutive four entries are distinct. The word agrees with $c$ on $P$ and $L$, and with $\kappa^{-1}\circ c$ on $R$, so it is an everywhere-defined Borel five-colouring of $G$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.62cm,font=\small]
\node (top) at (0,3.3) {$x$};
\node (l2) at (-1.55,2.2) {$0x$};
\node (r2) at (1.55,2.2) {$1x$};
\node (l1) at (-1.55,1.1) {$10x$};
\node (r1) at (1.55,1.1) {$11x$};
\node (l0) at (-1.55,0) {$010x$};
\node (r0) at (1.55,0) {$011x$};
\draw[accent,thick] (l0)--(l1) (r0)--(r1) (l2)--(top);
\draw[rust,thick,dashed] (l1)--(l2) (r1)--(r2) (r2)--(top);
\draw[accent,thick] (3.3,2.6)--(3.9,2.6) node[right,black] {Prefix 0 preserves the sign.};
\draw[rust,thick,dashed] (3.3,1.65)--(3.9,1.65) node[right,black] {Prefix 1 reverses the sign.};
\end{tikzpicture}
\caption{Two leaves with the same first two bits reach a common ancestor after three steps. The left branch reverses the sign once and the right branch twice. Flipping a single distant bit therefore forces opposite signs, even though the rooted label neighbourhoods used in a finite approximation have the same conditional law. Only the two ancestral paths are shown.}
\label{fig:canopy}
\end{figure}

\section{Independent labels}

The same example retains its obstruction when a colouring rule also knows a family of independent uniform vertex labels on its component. Equivalently, put an independent vector of fifteen uniform labels on each base-tree vertex, one for each representative there, and reroot the same labels as one moves around a component.

Suppose such a measurable rule produced a proper four-colouring on this extension, and read its sign $f$ at a level-zero leaf as above. Given $x$, couple that leaf to the leaf $y$ obtained by flipping just its $m$-th bit, keeping the labels on their common component unchanged. The two paths to their common level-$m$ ancestor have digit sums of opposite parity, so their signs have product $-1$ almost surely. Both rooted labelled leaves have the same marginal law.

Approximate $f$ in $L^2$, within $\varepsilon$, by its conditional expectation $g$ given the first $r$ bits and all labels in the finite descendant tree of its level-$r$ ancestor. Those labels are indexed by binary child addresses relative to that ancestor. These $\sigma$-fields increase to the whole rooted labelled information because the bits specify the root, and the finite descendant trees exhaust the component. Thus $r$ can be chosen for any $\varepsilon>0$. Choose $m>r$. The two leaves have identical first $r$ bits and their two finite descendant trees are disjoint. Conditional on $x$, their two evaluations of $g$ are independent with the same distribution, so the expected product of those evaluations is nonnegative. Since $|f|,|g|\le1$ and both marginals coincide, replacing the two values of $g$ by the corresponding values of $f$ changes the expectation by at most $2\varepsilon$. Taking $\varepsilon<1/2$ contradicts the product $-1$. This concludes the proof of Theorem~\ref{tait:thm:main}.

\endgroup\paragraph{Finite verification.} The accompanying Python script updates the oriented face list after each stacking operation. It verifies the three seam orientations, the four-clique constraints in the five-colour word, and the normal and twisted identifications. The measure-theoretic obstruction is proved above.

\par\FloatBarrier\Needspace{8\baselineskip}

\par\smallskip\noindent\textit{Provenance.} ChatGPT generated this proposed proof in response to questions posed by Jonathan Noel. The draft is offered for independent mathematical review.

\end{document}